\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,xcolor}
\usepackage[inner=28mm,outer=28mm,top=28mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{hyperref}
\definecolor{refblue}{RGB}{28,119,175}
\definecolor{citered}{RGB}{171,38,47}
\hypersetup{colorlinks=true,linkcolor=refblue,citecolor=citered,urlcolor=refblue,
 bookmarksnumbered=true,pdfauthor={Qiyue Tang},pdftitle={On Hilbert's Thirteenth Problem}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\RD}{RD}
\DeclareMathOperator{\trdeg}{trdeg}
\title{On Hilbert's Thirteenth Problem}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
We prove that the resolvent degree of the general polynomial of degree $N$
over $\C$ is at most $N-2-\lfloor\sqrt N\rfloor$ for every $N\ge16$.
\end{abstract}
\maketitle

\section{Introduction}

Let $N$ be a positive integer and $a_1,\ldots,a_N$ independent variables
over $\C$. The \emph{resolvent degree}
$\RD(N)$ is the least nonnegative integer $m$ for which the equation
\[
 X^N+a_1X^{N-1}+\cdots+a_N=0
\]
has a root in the last field of a finite tower
\[
 \C(a_1,\ldots,a_N)=F_0\subseteq F_1\subseteq\cdots\subseteq F_s
\]
of the following kind. For $1\le i\le s$, one has $F_i=F_{i-1}(\alpha_i)$,
where $\alpha_i$ is a root of a nonzero polynomial over $F_{i-1}$ whose
coefficients generate a field of transcendence degree at most $m$ over
$\C$. The coefficients at each step may involve all the elements
obtained at the preceding steps.

In Problem 13 of the published version of his Paris address, Hilbert \cite[pp.~280--281]{Hil00}
considered the equation
\[
 X^7+xX^3+yX^2+zX+1=0.
\]
He asked whether its solution could be obtained by finitely many
superpositions of continuous functions of two variables. Arnol'd
\cite{Arn57} treated continuous functions of three variables.
Kolmogorov \cite{Kol57} proved that every continuous real-valued
function on a cube is a superposition of continuous functions of one
variable and addition. The algebraic form of Hilbert's question is
whether $\RD(7)=3$. For the algebraic formulation see
Brauer \cite{Bra75}, Arnol'd and Shimura \cite{AS76}, and Farb and
Wolfson \cite{FW19}.

The bound $\RD(7)\le3$ comes from the elimination of coefficients.
Tschirnhaus \cite{Tsc83} replaced each root $x_i$ of an equation by
$T(x_i)$ for a polynomial $T$. The vanishing of the first $d$ coefficients
after the leading term gives homogeneous equations of degrees
$1,\ldots,d$ in the coefficients of $T$. Bring \cite{Bri86} reduced the
general quintic to a one-parameter equation. In his study of Jerrard's
method, Hamilton \cite{Ham37} showed how to eliminate three coefficients
by means of equations of degree at most three for every $N\ge5$.
For example, the resulting septic has the form
$Z^7+b_4Z^3+b_5Z^2+b_6Z+b_7$. If $b_7\ne0$, put $Z=\gamma X$
with $\gamma^7=b_7$ and divide by $b_7$. This gives Hilbert's equation
with $x=b_4/\gamma^4$, $y=b_5/\gamma^5$ and $z=b_6/\gamma^6$.

For a positive integer $r$, we follow \cite{RS26,GG26} and set
\[
 \HH(r)=\min\{N\ge1\mid \RD(N)\le N-r\}.
\]
Hamilton's construction gives a finite upper bound for each $r$.
For example, he obtained the degrees $47$ and $923$ for the elimination
of five and six coefficients, respectively. Sylvester \cite{Syl87}
lowered these bounds to $44$ and $905$. See also
\cite[\S\S4--5]{Dix93}.

In 1927 Hilbert \cite{Hil27} and Wiman \cite{Wim27} gave arguments
for $\RD(9)\le4$, whence $\HH(5)\le9$. Segre \cite{Seg45} studied
this reduction and its extension to higher degrees. Dixmier
\cite[\S8 and Appendix]{Dix93} explained the genericity issue in
the two earlier arguments and gave a detailed proof of the bound in
degree nine. Brauer \cite[Theorem~1]{Bra75} proved that
$\HH(r)\le (r-1)!+1$ for $r\ge4$.

Wolfson \cite[Theorem~1.1]{Wol20} used linear spaces on hypersurfaces
to obtain $\HH(6)\le41$ and $\HH(7)\le121$. Sutherland
\cite[Theorems~3.7 and 3.10]{Sut21} obtained $\HH(6)\le21$ and
$\HH(7)\le109$. Heberle \cite{Heb21} independently proved
$\RD(21)\le15$. By studying points on intersections of hypersurfaces,
G\'omez-Gonz\'ales \cite[Theorem~1.1]{GG25} obtained $\HH(7)\le74$
and $\HH(8)\le211$.

Recently Reichstein and Scavia \cite[Theorem~1.2]{RS26} proved that
\begin{equation}\label{eq:RS}
 \RD(N)\le N-2-\lfloor\sqrt{N-2}\rfloor\qquad(N\ge5).
\end{equation}
For $r\ge4$ this gives $\HH(r)\le(r-2)^2+2$. For the same range of $r$,
they asked whether $1+2+\cdots+(r-1)<N$ suffices for $\RD(N)\le N-r$.
This inequality is the Fano condition for the complete intersection
in $\mathbb P^{N-1}$ defined by the first $r-1$ elementary symmetric
polynomials. An affirmative answer would give
$\HH(r)\le\binom r2+1$. G\'omez-Gonz\'ales \cite[Theorem~1]{GG26} proved
$\RD(N)\le N-6$ for $N\ge16$ and $\RD(N)\le N-7$ for $N\ge22$.

Our main result is the following.

\begin{theorem}\label{thm:main}
Let $k\ge4$ and $N\ge k^2$ be integers. Then $\RD(N)\le N-k-2$.
\end{theorem}

\begin{corollary}\label{cor:bounds}
For $N\ge16$ we have $\RD(N)\le N-2-\lfloor\sqrt N\rfloor$.
For $r\ge6$ we have $\RD(N)\le N-r$ for every $N\ge(r-2)^2$.
In particular, $\HH(r)\le(r-2)^2$.
\end{corollary}
\begin{proof}
Take $k=\lfloor\sqrt N\rfloor$ and $k=r-2$, respectively, in
Theorem~\ref{thm:main}.
\end{proof}

Let $N\ge16$ and $k=\lfloor\sqrt N\rfloor$. Since
$(k-1)^2\le k^2-2\le N-2$, we have $\lfloor\sqrt{N-2}\rfloor=k-1$
precisely when $N=k^2$ or $N=k^2+1$. In these two degrees
Corollary~\ref{cor:bounds} lowers the bound in \eqref{eq:RS} by one.
At $N=16,17$ the bound agrees with \cite[Theorem~1(a)]{GG26}.
For $r=7$ the bound in \cite[Theorem~1(b)]{GG26} starts at $22$,
whereas Corollary~\ref{cor:bounds} gives $25$.
For $k=6$ we obtain
\[
 \RD(36)\le28,\qquad \RD(37)\le29,\qquad \HH(8)\le36.
\]
This improves the bound $\HH(8)\le38$ in \cite{RS26}.
The Fano condition in this case is $N\ge29$.
See \cite[Remark~1]{GG26} for the difficulty at $N=37$.
More generally, for each $r\ge8$ the sufficient degree in
\cite[(1.1)]{RS26} decreases by two.

We use the extremal choice of a polynomial due to Reichstein and
Scavia \cite[\S3]{RS26}. Suppose that the first nonzero coefficient
after the leading term has index $u$. For $u=k+1$ we use their
expansion in the constant term. For $2\le u\le k$ a polynomial
transformation of degree $u$ uses power sums up to order $u^2$, hence
up to $u^2-u$ parameters after normalization. We allow a simple pole at one finite point
and take the polynomial part to have degree at most $u-1$. We subtract a multiple of evaluation at zero from the trace.
The choice of the pole makes the first negative moment of this
functional zero. A dilation normalizes the second negative moment
relative to the $u$-th moment to $0$ or $1$. The remaining equations
involve at most $u^2-u-2$ parameters.

\section{Towers and homogeneous equations}\label{sec:pre}

Let $F$ be a field containing $\C$ and fix an algebraic closure
$\Omega$ of $F$. Let $m$ be a positive integer. A finite tower with $F_0=F$ is
\emph{admissible} if each adjoining step satisfies the condition in
the introduction for this $m$. We take all its fields
inside $\Omega$. Let $K$ be the union of the last fields of all
admissible towers, including the tower of length zero.
For a subfield $E$ of $\Omega$ denote by $\overline E$ the set of
elements of $\Omega$ algebraic over $E$.

\begin{lemma}\label{lem:tower}
The set $K$ is a field. Every finite subset of $K$ is contained in the
last field of one admissible tower. Moreover,
\begin{equation}\label{eq:closure}
 \C\subseteq E\subseteq K,\quad \trdeg_{\C}E\le m
 \quad\Longrightarrow\quad \overline E\subseteq K .
\end{equation}
\end{lemma}
\begin{proof}
Given two towers, start with the first one and then adjoin, in order,
the generators of the second. At each step the original polynomial
still has its coefficients in the current field. Their field over
$\C$ is unchanged. Thus the resulting tower is admissible and
contains both last fields. Iteration proves the assertion about
finite subsets, which also implies that $K$ is a field.

Let $\alpha\in\overline E$. Take a nonzero polynomial over $E$ having
$\alpha$ as a root. Put its finitely many coefficients in the last
field of one tower. Adjoining $\alpha$ is an admissible step, proving
\eqref{eq:closure}.
\end{proof}

In particular, if $b\in K$ and $e\ge1$, every root of $Z^e-b$ belongs
to $K$, since $\trdeg_{\C}\C(b)\le1$. Also $\overline E$ is algebraically
closed. Indeed, a root in $\Omega$ of a nonzero polynomial over $\overline E$
is algebraic over the finite extension of $E$ generated by its
coefficients, hence over $E$.

\begin{lemma}\label{lem:forms}
Let $E$ be an algebraically closed field. Any $s<b$ homogeneous
polynomials of positive degrees in $b$ variables over $E$ have a
common zero in $E^b$ different from the origin.
\end{lemma}
\begin{proof}
We first show that every nonzero finitely generated commutative
$E$-algebra with identity admits an $E$-algebra homomorphism to $E$.
Taking the quotient by a maximal ideal gives a field $M$ finitely
generated as an $E$-algebra. Choose a maximal algebraically independent
subset $z_1,\ldots,z_q$ of a finite set of algebra generators.
Each remaining generator satisfies a monic equation over
$E(z_1,\ldots,z_q)$. For some nonzero $h\in E[z_1,\ldots,z_q]$ all
coefficients of these equations belong to $A=E[z_1,\ldots,z_q,1/h]$.
Since $M$ is a field, $1/h\in M$. Thus the remaining generators
generate $M$ over $A$. Their monic equations reduce all powers to
bounded powers, so $M$ is a finite $A$-module.

For commutative rings $A\subseteq B$ with $B$ finite as an $A$-module,
each $y\in B$ is integral over $A$. Indeed, for a column $v$ of module
generators including $1$ write $yv=Cv$ with entries of $C$ in $A$.
Multiplication by the adjugate of $yI-C$ gives $\det(yI-C)v=0$.
The entry $1$ gives a monic equation for $y$. Apply this to $M$.
If $0\ne a\in A$, multiplying a monic equation of degree $l$ for
$a^{-1}$ by $a^{l-1}$ gives $a^{-1}\in A$. Thus $A$ is a field.
If $q>0$, choose $c\in E$ for which $z_1-c$ does not divide $h$.
This is possible since $E$ is infinite. The element $z_1-c$ cannot be a
unit in $A$, since then it would divide a power of $h$ in the polynomial
ring. Hence $q=0$, and $M=E$.

Now let $R=E[t_1,\ldots,t_b]$ and let $I=(g_1,\ldots,g_s)$ be the
ideal generated by the given forms. Discard zero forms. If the origin
is their only common zero, then $(R/I)[1/t_i]$ is the zero ring for
each $i$. Indeed, adjoining $1/t_i$ gives a finitely generated
$E$-algebra. If it were nonzero, a homomorphism to $E$ would give a
common zero with $t_i\ne0$. By the definition of localization, $t_i^{d_i}\in I$
for some $d_i\ge1$. Every monomial of degree greater than
$\sum_i(d_i-1)$ belongs to $I$. For such a monomial $w$, take the
component of degree $\deg w$ in an expression $w=\sum_j h_jg_j$.
Each nonzero $h_j$ can thus be taken homogeneous of degree
$\deg w-\deg g_j<\deg w$. Induction on degree shows that the
monomials of degree at most $\sum_i(d_i-1)$ generate $R$ as a module
over $E[g_1,\ldots,g_s]$. The determinant argument shows that the
$t_i$ are algebraic over $E(g_1,\ldots,g_s)$. Consequently
$b=\trdeg_E E(t_1,\ldots,t_b)\le s$, a contradiction.
\end{proof}

\section{The choice of the polynomial}\label{sec:choice}

Fix integers $k\ge4$ and $N\ge k^2$. Put
\[
 m=N-k-2\ge k^2-k-2\ge10 .
\]
Let $F$, $\Omega$ and $K$ be as in Section~\ref{sec:pre}. We shall
prove that every monic polynomial over $K$ of degree at most $N$
splits over $K$. We follow the extremal argument of
\cite[\S3]{RS26}, allowing rational functions in the transformation.

Suppose the assertion fails. Choose a monic polynomial $f\in K[X]$
of least degree $n\le N$ which does not split over $K$. Among all such
polynomials of degree $n$, choose one for which the least index $u$
with $c_u\ne0$ in
\[
 f(X)=X^n+c_1X^{n-1}+\cdots+c_n
\]
is as large as possible. We have $n\ge2$ and $f$ is irreducible,
since otherwise all its irreducible factors split by minimality.
In particular $c_n\ne0$. The coefficient of $X^{n-1}$ in
$f(X-c_1/n)$ is zero, and translation preserves splitting. Hence
$u\ge2$. Take $\beta\in K$ with $\beta^u=c_u$. After replacing $f(X)$
by $\beta^{-n}f(\beta X)$ and relabeling the coefficients, we have
\begin{equation}\label{eq:f}
 f(X)=X^n+X^{n-u}+\sum_{i=u+1}^n c_i X^{n-i}.
\end{equation}
If $n-u\le m$, then \eqref{eq:closure} applied to
$\C(c_{u+1},\ldots,c_n)$ gives all roots of $f$ in $K$. Thus
\begin{equation}\label{eq:range}
 n-u\ge m+1,\qquad 2\le u\le n-m-1\le k+1.
\end{equation}

Let $x_1,\ldots,x_n\in\Omega$ be the roots of $f$. They are distinct
since $f$ is irreducible in characteristic zero. For $R\in K(X)$
regular at all the $x_i$, put
\[
 \tau(R)=\sum_{i=1}^n R(x_i),\qquad
 g_R(Z)=\prod_{i=1}^n (Z-R(x_i)).
\]
Then $\tau(R)\in K$ and $g_R\in K[Z]$. Indeed, a denominator of $R$
which is nonzero at the roots is relatively prime to $f$ and hence
invertible modulo $f$. Multiplication by $R$ on $K[X]/(f)$ has a
matrix over $K$. Over $\Omega$ the evaluation map
\[
 \Omega[X]/(f)\longrightarrow\Omega^n,\qquad
 A\longmapsto (A(x_1),\ldots,A(x_n))
\]
is an isomorphism, since a polynomial of degree less than $n$ vanishing
at all $x_i$ is zero and the dimensions are equal. The matrix in
these coordinates is diagonal with entries $R(x_i)$. Its trace and
characteristic polynomial are $\tau(R)$ and $g_R$.

Write $B_R(z)=\prod_i(1-zR(x_i))=1+\sum_{j=1}^n b_j z^j$.
Taking the logarithmic derivative and expanding each geometric series
gives the formal identity
\begin{equation}\label{eq:deriv}
 -\frac{zB_R'(z)}{B_R(z)}
 =\sum_{i=1}^n\frac{zR(x_i)}{1-zR(x_i)}
 =\sum_{h\ge1}\tau(R^h)z^h .
\end{equation}
Multiplying by $B_R$ and comparing coefficients, with $b_0=1$, gives
\begin{equation}\label{eq:Newton}
 -j b_j=\sum_{h=1}^j b_{j-h}\tau(R^h)\qquad(1\le j\le n).
\end{equation}
In particular, taking $R=X$ in \eqref{eq:Newton} and using
\eqref{eq:f} successively for $j=1,\ldots,u$ yields
\begin{equation}\label{eq:trace}
 \tau(X^j)=0\quad(1\le j<u),\qquad \tau(X^u)=-u .
\end{equation}

\begin{lemma}\label{lem:extreme}
Let $P,Q\in K[X]$ have degrees less than $n$, with $Q\ne0$.
If $R=P/Q$ satisfies $\tau(R^j)=0$ for $1\le j\le u$, then $P=0$.
\end{lemma}
\begin{proof}
By irreducibility $Q(x_i)\ne0$ for every $i$. Equation
\eqref{eq:Newton} gives $b_1=\cdots=b_u=0$. Hence
$g_R(Z)=Z^nB_R(1/Z)$ either equals $Z^n$ or has its first
nonzero coefficient after the leading term at an index greater than
$u$. In the latter case it splits over $K$ by the choice of $u$.
In either case $a=R(x_1)$ belongs to $K$. Since $f$ is the minimal polynomial
of $x_1$, it divides $P-aQ$. The degree bound gives $P=aQ$. Now $0=\tau(R)=na$, so $a=0$.
\end{proof}

\begin{lemma}\label{lem:last}
We have $u\le k$.
\end{lemma}
\begin{proof}
Suppose $u=k+1$. By \eqref{eq:range},
$n\ge m+1+u=N$, so $n=N$. We separate the constant term as in
\cite[\S3]{RS26}. Set $E=\C(c_{u+1},\ldots,c_{n-1})$. There are
$n-u-1=m$ generators, so $\overline E\subseteq K$.

Let $C$ be an indeterminate and write
\[
 B(z)=1+z^u+\sum_{i=u+1}^{n-1}c_i z^i+Cz^n,\qquad
 -\frac{zB'(z)}{B(z)}=\sum_{h\ge1}p_h(C)z^h .
\]
Here the derivative is taken with respect to $z$. In
$1/B(z)=\sum_{l\ge0}(1-B(z))^l$ every occurrence of $C$ contributes
a factor $z^n$. The same holds in $zB'(z)$. Consequently
$p_h(C)\in E[C]$ and $\deg_C p_h\le\lfloor h/n\rfloor$.
By \eqref{eq:deriv}, $p_h(c_n)=\tau(X^h)$. Set $p_0(C)=n$.

Take $T(X)=\sum_{i=0}^{n-1}t_iX^i$ with indeterminate coefficients.
For $1\le j\le u$ write $T(X)^j=\sum_{h=0}^{j(n-1)}A_{j,h}X^h$.
The $A_{j,h}$ are homogeneous of degree $j$ in the $t_i$. Since
$j(n-1)<jn$, we can write
\[
 \sum_{h=0}^{j(n-1)} A_{j,h}p_h(C)
     =\sum_{l=0}^{j-1}C^l G_{j,l}(t_0,\ldots,t_{n-1}),
\]
where each $G_{j,l}$ is zero or a form of degree $j$ over $E$.
Their number is at most $\sum_{j=1}^u j=(k+1)(k+2)/2$. We have
\[
 n-\frac{(k+1)(k+2)}2
 \ge k^2-\frac{(k+1)(k+2)}2
 =1+\frac{(k-4)(k+1)}2>0.
\]
By Lemma~\ref{lem:forms} these forms have a nontrivial common zero over
$\overline E$. For this choice of the $t_i$, evaluation at $C=c_n$
gives $\tau(T^j)=0$ for $1\le j\le u$. This contradicts
Lemma~\ref{lem:extreme} with $P=T$ and $Q=1$.
\end{proof}

\section{Rational Tschirnhaus transformations}\label{sec:pole}

We retain the notation of Section~\ref{sec:choice}. By
Lemma~\ref{lem:last} we have $2\le u\le k$. For a rational function
$R\in K(X)$ regular at $0,x_1,\ldots,x_n$ define
\[
 L(R)=\tau(R)-nR(0).
\]
This is a $K$-linear functional and $L(1)=0$. If $S=R-R(0)$,
then $S(0)=0$, so for $j\ge1$ we have
\begin{equation}\label{eq:restore}
 \tau(S^j)=L(S^j)
 =\sum_{b=0}^j\binom jb(-R(0))^{j-b}L(R^b).
\end{equation}
It therefore suffices to make $L(R^j)$ vanish for $1\le j\le u$,
provided $S$ is nonzero and has numerator and denominator of degrees
less than $n$.

\begin{lemma}\label{lem:pole}
There exist $p,\lambda\in K\setminus\{0\}$ such that
$Y=\lambda(X-p)$ satisfies
\begin{equation}\label{eq:mom}
 L(Y^j)=0\quad(-1\le j<u),\qquad
 L(Y^u)\ne0,\qquad \frac{L(Y^{-2})}{L(Y^u)}\in\{0,1\}.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:f} the polynomial
\[
 h(X)=Xf'(X)-nf(X)
 =-uX^{n-u}-\sum_{i=u+1}^n i c_i X^{n-i}
\]
has degree $n-u$ strictly between $0$ and $n$. The monic polynomial $-h/u$
splits over $K$ by minimality of $n$. Choose any root $p\in K$. Then $p\ne0$ since
$h(0)=-nf(0)\ne0$, and $f(p)\ne0$ by irreducibility. Thus $p$ is
a critical point of $X^{-n}f(X)$, whose derivative is $X^{-n-1}h(X)$.
For $W=X-p$ we have
\[
 L(W^{-1})=\sum_{i=1}^n\frac1{x_i-p}+\frac np
 =-\frac{f'(p)}{f(p)}+\frac np=0,
\]
where the second equality follows by differentiating
$f(X)=\prod_i(X-x_i)$. Using $L(1)=0$, \eqref{eq:trace} and the
binomial theorem, we obtain
\[
 L(W^j)=\sum_{b=0}^j\binom jb(-p)^{j-b}L(X^b)
 =\begin{cases}
   0&\text{if }0\le j<u,\\
   -u&\text{if }j=u.
  \end{cases}
\]
If $L(W^{-2})=0$, take $\lambda=1$. Otherwise choose
$\lambda\in K$ with
\[
 \lambda^{u+2}=\frac{L(W^{-2})}{-u}.
\]
This is possible by Lemma~\ref{lem:tower}. In both cases $\lambda\ne0$.
Since $L(Y^j)=\lambda^j L(W^j)$ for every integer $j$, we get
\[
 L(Y^u)=-u\lambda^u,\qquad
 \frac{L(Y^{-2})}{L(Y^u)}
 =\frac{L(W^{-2})}{-u\lambda^{u+2}}.
\]
These identities give \eqref{eq:mom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $Y$ as in Lemma~\ref{lem:pole}. In $u$ variables put
\[
 T(X)=t_0Y^{-1}+\sum_{i=1}^{u-1} t_i Y^i .
\]
Apply $L$ coefficientwise in the $t_i$. By \eqref{eq:mom},
$L(T)=0$. For $2\le j\le u$, expand
\[
 T^j=\sum_{a=-j}^{j(u-1)} A_{j,a}(t_0,\ldots,t_{u-1})Y^a.
\]
Indeed each term in the product has an exponent equal to a sum of
$j$ elements of $\{-1,1,\ldots,u-1\}$, and $A_{j,a}$ is the sum of
the corresponding products of $j$ variables. In particular these
coefficients are forms over $\C$. Write $D=L(Y^u)$. Then
\begin{equation}\label{eq:ratios}
 \frac{L(T^j)}{D}
 =\sum_{a=-j}^{j(u-1)} A_{j,a}\frac{L(Y^a)}{D}.
\end{equation}
By \eqref{eq:mom} the ratios at $a=-2,-1,0,\ldots,u$ all lie in
$\C$. Thus the forms in \eqref{eq:ratios} are defined over the
subfield $E$ of $K$ generated over $\C$ by
\begin{equation}\label{eq:list}
 \frac{L(Y^{-b})}{D}\quad(3\le b\le u),\qquad
 \frac{L(Y^c)}{D}\quad(u+1\le c\le u(u-1)).
\end{equation}
The number of entries in \eqref{eq:list} is
\[
 (u-2)+\bigl(u(u-1)-u\bigr)=u^2-u-2\le k^2-k-2\le m.
\]
Hence $\overline E\subseteq K$ by \eqref{eq:closure}.
For $u=2$ both lists are empty, $E=\C$ and the only equation is
$t_1^2+\epsilon t_0^2=0$, where $\epsilon=L(Y^{-2})/D\in\{0,1\}$.

When $u=k=6$ and $N=36$, the negative exponents
in \eqref{eq:list} are $-6,-5,-4,-3$ and the positive ones are
$7,\ldots,30$. Thus $4+24=28$ parameters suffice for the five
equations in six variables.

In general, the $j$-th form in \eqref{eq:ratios} is homogeneous of
degree $j$ or zero. By Lemma~\ref{lem:forms} the $u-1$ forms have
a common zero $(t_0,\ldots,t_{u-1})\in\overline E^{\,u}$ different
from the origin. Each coordinate is algebraic over $E$. Thus we can
adjoin these coordinates successively using polynomials over $E$.
We now have $L(T^j)=0$ for $0\le j\le u$. Since
$Y(x_i)\ne0$ for all $i$ and $Y(0)=-\lambda p\ne0$, we may put
\[
 S=T-T(0),\qquad
 T(0)=\frac{t_0}{-\lambda p}+\sum_{i=1}^{u-1}t_i(-\lambda p)^i\in K.
\]
Formula \eqref{eq:restore} gives $\tau(S^j)=0$ for $1\le j\le u$.
Multiplication by $Y$ gives
\[
 YS=t_0-T(0)Y+\sum_{i=1}^{u-1}t_iY^{i+1}.
\]
This polynomial is nonzero. Its constant coefficient in $Y$ is $t_0$,
and the coefficients of $Y^2,\ldots,Y^u$ are $t_1,\ldots,t_{u-1}$.
Since $Y$ is linear in $X$ with nonzero leading coefficient, $YS$
has degree at most $u<n$ in $X$. Lemma~\ref{lem:extreme} applied
to $P=YS$ and $Q=Y$ gives a contradiction.

Thus every monic polynomial over $K$ of degree at most $N$ splits
over $K$. Taking $F=\C(a_1,\ldots,a_N)$, we find that all the roots
of the general polynomial of degree $N$ belong to $K$. By
Lemma~\ref{lem:tower} they belong to the last field of a single
admissible tower. Hence $\RD(N)\le m=N-k-2$.
\end{proof}

\end{document}